\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.02in,top=0.98in,bottom=1.04in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,xcolor}
\usepackage[unicode]{hyperref}
\usepackage{bookmark}
\definecolor{link}{RGB}{10,70,103}
\hypersetup{colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
 pdfauthor={Tom He},pdftitle={The Gaussian MMSE curve and all moments do not determine the input law}}
\setlist{leftmargin=*,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathcal N}
\newcommand{\cL}{\mathcal L}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\MM}{\mathsf M}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Gnorm}[1]{\big\|#1\big\|_{\mathcal G}}
\newcommand{\dd}{\,d}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\ensuremath{\,}#1}}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title{\vspace{-1.65em}\Large\bfseries The Gaussian MMSE curve and all moments\\[2pt]
do not determine the input law}
\author{Tom He}
\date{}
\begin{document}
\maketitle
\vspace{-2.4em}
\begin{abstract}
We construct a continuum of distinct symmetric probability laws of variance one
with the same moments of every order and the same minimum mean-square error
at every signal-to-noise ratio in a scalar Gaussian channel. All absolute moments
are finite. The laws can be discrete with locally finite support or have strictly
positive Schwartz densities that extend to entire functions. In the latter case
the whole family can be placed arbitrarily close to the standard Gaussian in
total variation. The construction extends the counterexample of Lara Benitez.
We shorten the range of dilations as the number of matched moments increases
and correct the next moment by adding positive measures. These two steps
control the absolute moments and preserve the accuracy of the approximation
to the error curve.
\end{abstract}

\section{Introduction}
Let $G\sim\N(0,1)$ be independent of a real random variable $X$ with
$\E X^2<\infty$. For a signal-to-noise ratio $s\ge0$, write
\begin{equation}\label{eq:mm}
 \MM_X(s)=\E\big[(X-\E[X\mid\sqrt{s}X+G])^2\big].
\end{equation}
The function $\MM_X$ is the minimum mean-square error (MMSE) curve of $X$.
It is invariant under translation and reflection of the input.
Guo, Wu, Shamai and Verd\'u \cite[Conjecture~1]{guo} asked whether
$\MM_X$ determines the law of a centered input up to reflection.

Lara Benitez \cite[Theorem~1]{lb} constructed two inequivalent laws with
identical MMSE curves. Both have infinite absolute moments of every order
$p\ge8000$ \cite[Section~3]{lb}. In \cite[p.~2]{lb} he asks whether
identification up to these symmetries holds when all absolute moments are
finite. The following theorem answers this question.

\begin{thm}\label{th:main}
There are pairwise distinct symmetric laws $\cL(X_\omega)$ indexed by
$\omega\in\{0,1\}^{\mathbb N}$ such that $\E X_\omega^2=1$ and
$\sup_\omega\E|X_\omega|^p<\infty$ for each $p>0$. For all $\omega,\nu$,
\begin{equation}\label{eq:equality}
 \E X_\omega^k=\E X_\nu^k\quad(k=0,1,\ldots),\qquad
 \MM_{X_\omega}(s)=\MM_{X_\nu}(s)\quad(s\ge0).
\end{equation}
The laws may be chosen to have countable, locally finite supports.
Alternatively, for any $\eps>0$, they may be chosen to have strictly positive
Schwartz densities extending to entire functions, with
$\sup_\omega\TV(\cL(X_\omega),\N(0,1))<\eps$.
\end{thm}

Centering excludes nonzero translations and symmetry makes reflection
immaterial. The common moment sequence is indeterminate because it has
distinct representing laws. Theorem~\ref{th:main} leaves open identification
for bounded inputs. It is also compatible with results that assume moment
determinacy and impose conditions on the cumulants, such as
Mansanarez, Poly and Swan \cite[Theorem~2.12]{mps}.

\begin{cor}\label{cor:heat}
For either family in Theorem~\ref{th:main}, the differential entropy and
the Fisher information for location of $X_\omega+\sqrt{a}G$ are independent
of $\omega$ at every $a>0$.
\end{cor}
\begin{proof}
Write $Y=X+\sqrt aG$ and use natural logarithms. Its density $p$ is bounded
and $Y$ has finite variance, so its entropy is finite. By the I--MMSE identity
\cite[Theorem~1]{immse}, as in \cite[(1.2)]{lb},
\[
 h(Y)=\tfrac12\log(2\pi e a)+\tfrac12\int_0^{1/a}\MM_X(s)\dd s .
\]
Differentiating the Gaussian convolution gives
$p'(y)/p(y)=(\E[X\mid Y=y]-y)/a$. The decomposition of $X-Y$ into
$X-\E[X\mid Y]$ and $\E[X\mid Y]-Y$ is orthogonal in $L^2$. Thus
\[
 a=\E(X-Y)^2=\MM_X(1/a)+a^2J(Y),\qquad
 J(Y)=\E\big[(p'(Y)/p(Y))^2\big].
\]
Apply \eqref{eq:equality} to both formulas.
\end{proof}

\subsection{Why the scale of the construction matters}
Our proof uses the weighted Fourier norm, separated groups of atoms and
central atom construction of Lara Benitez \cite[Sections~2--6]{lb}.
In that construction, a step with error $e^{-L}$ adds small groups at
distances of order $e^{cL}$ from the origin for a fixed $c>0$.
A group of mass $e^{-CL}$ at such a distance contributes on the scale
$e^{(cp-C)L}$ to the absolute moment of order $p$. Matching more moments
between the two laws does not reduce this contribution.

We let $m$ denote the first degree at which the current measures may
disagree. The two scales in our construction are
\begin{equation}\label{eq:scales}
 q=m/10^6,\qquad \ell=L/q .
\end{equation}
The mass added at one step is at most $e^{-0.8L}$ and the new sites have
absolute value at most $e^{0.27\ell}$. For each fixed $p$, the product
$e^{-0.8L}e^{0.27p\ell}$ becomes summable as $q$ increases. The identity
$m\ell=10^6L$ still gives exponential accuracy in $L$ when a local
Taylor remainder is raised to the $m$th power.

Two facts allow $m$ to increase. First, a Fourier approximation with a
strip of height proportional to $q$ requires logarithmic dilations of size
only $O(L/q)$. Second, a signed finite difference of order $m$, embedded
in a positive measure, corrects degree $m$ without changing lower moment
differences. Reflection then gives agreement through degree $m+1$.
We apply the same corrections simultaneously to a finite family and
split each member into two distinct extensions.

Section~\ref{sec:basic} gives the analytic estimates and states the
approximation lemma. Sections~\ref{sec:step} and~\ref{sec:limit} prove
Theorem~\ref{th:main} from that lemma. Sections~\ref{sec:Fourier}
and~\ref{sec:atom} prove the approximation lemma. Throughout a single
step, $m\ge10^6$ is a fixed even integer. Constants denoted by $C_m$ and
thresholds for $L$ may depend on $m$ and may change between displays.
The rule for increasing $m$ in Section~\ref{sec:limit} uses only the
existence of these thresholds.

\section{Finite measures and approximation of their error curves}\label{sec:basic}

For a nonzero finite positive measure $P$ with finite second moment,
let $|P|$ be its mass and $\MM_P=|P|\MM_X$ for $X\sim P/|P|$.
Define
\begin{equation}\label{eq:prof}
 B_P(s)=s\MM_P(s),\qquad b_P(x)=B_P(e^x).
\end{equation}
If $Q$ is the image of $wP$ under $u\mapsto c\pm a u$, where $a,w>0$,
rescaling the observation in \eqref{eq:mm} gives
\begin{equation}\label{eq:scale}
 \MM_Q(s)=wa^2\MM_P(a^2s),\qquad
 b_Q(x)=w b_P(x+2\log a).
\end{equation}
Following Lara Benitez \cite[(2.2)--(2.3)]{lb}, we measure the error of integrable
profiles by
\begin{equation}\label{eq:norm}
 \widehat f(z)=\int_{\R}e^{-izx}f(x)\dd x,\qquad
 W(u)=e^{2\sqrt{\pi|u|}},\qquad
 \Gnorm f=\sup_{u\in\R} W(u)|\widehat f(u)|.
\end{equation}
The transform at complex $z$ is used where the integral converges absolutely.
Translations preserve this norm. Since $W^{-1}\in L^1(\R)$, Fourier
inversion gives $\|f\|_\infty\le(2\pi)^{-1}\|W^{-1}\|_1\Gnorm f$
for each continuous integrable $f$ of finite norm.

\subsection{Gaussian integrals and local cancellation}
We record the estimates of \cite[Lemmas~8 and~9]{lb} and give their
proofs to specify the dependence on the moment order. Write $\poly(A)$
for a bound $C(1+A)^d$ with finite $C,d$, which may depend on a fixed
order when one is specified. For $s>0$ and $y\in\R$, let
\begin{align}
 D_{P,k}(s,y)&=\int u^k e^{-s(y-u)^2/2}\dd P(u)\qquad(k=0,1,2),\notag\\
 D_P&=D_{P,0},\qquad \mu_P=D_{P,1}/D_P,\qquad
 R_P=D_{P,2}-D_{P,1}^2/D_P .\label{eq:risk}
\end{align}
The observation $X+G/\sqrt{s}$ gives the same conditional mean as the
observation in \eqref{eq:mm}. Minimizing the weighted loss at each $y$ gives
\begin{equation}\label{eq:int}
 R_P(s,y)=\min_{t\in\R}\int(u-t)^2e^{-s(y-u)^2/2}\dd P(u),\qquad
 B_P(s)=\frac{s^{3/2}}{\sqrt{2\pi}}\int_\R R_P(s,y)\dd y.
\end{equation}
For complex $s$ with $\re s>0$ we use the algebraic expression in
\eqref{eq:risk} and the integral for $B_P$ in \eqref{eq:int}. All
complex powers on the right half-plane use the principal logarithm.

\begin{lem}[Sector estimates, {\cite[(2.4)--(2.9)]{lb}}]\label{lem:sector}
Suppose each measure, including each group below, is nonzero, finitely
supported and positive, with mass at most two and atom weights at least
$e^{-A}$. For sufficiently large $A$ put
$\theta_A=\pi/(A+10\log A+4)$. The functions $B_P$ are holomorphic
in a neighborhood of each $s\ne0$ with $|\arg s|\le\theta_A$.
In this sector the following bounds hold.
\begin{enumerate}[label=(\roman*)]
\item For any lower bound $\rho\ge0$ on the distance between distinct
sites of $P$,
\begin{equation}\label{eq:spacing}
 |B_P(s)|\le |P|\poly(A)\exp(-|s|\rho^2/128).
\end{equation}
\item If $P=\sum_{j=1}^J P_j$ and sites in different groups are at distance
at least $D_0$, then for an absolute $c>0$,
\begin{equation}\label{eq:interact}
 \left|B_P(s)-\sum_{j=1}^J B_{P_j}(s)\right|
 \le J^2\poly(A)\exp(-c|s|D_0^2).
\end{equation}
\item Suppose $P=\sum_jP_j$ and $Q=\sum_jQ_j$. For every $j$ suppose
$P_j,Q_j$ are supported in $[a_j-D,a_j+D]$ and have equal moments in
degrees $0,\ldots,m-1$. If $|s|D^2\le1$, then
\begin{equation}\label{eq:cancel}
 |B_P(s)-B_Q(s)|\le C_m\poly(A)(\sqrt{|s|}D)^m
                 \sum_j\|P_j-Q_j\|_{\rm var},
\end{equation}
where $\|\cdot\|_{\rm var}$ denotes the mass of the absolute signed measure.
\end{enumerate}
\end{lem}
\begin{proof}
Let $S=\re s$, $d=\min_{u\in\operatorname{supp}P}|y-u|$ and
$E_u=S((y-u)^2-d^2)/2$. In $e^{sd^2/2}D_P$ the terms with
$E_u\le A+5\log A$ have arguments in an interval of length at most
$\pi(A+5\log A)/(A+10\log A)$, since
$|\im s|/S\le\pi/(A+10\log A)$ for large $A$.
Projection on the bisector retains at least $c/A$ of their total modulus,
which before projection is at least $e^{-A}$. The remaining moduli sum
to at most $2e^{-A}A^{-5}$. Consequently
\begin{equation}\label{eq:den}
 |D_P(s,y)|\ge (c/A)D_P(S,y).
\end{equation}
The inequality for $|\im s|/S$ has slack, so the argument applies in
a slightly larger sector. On compact subsets, \eqref{eq:den} bounds
the quotient in \eqref{eq:risk} by a constant times an integrable sum
of Gaussians. This proves holomorphy.

Under the posterior probabilities proportional to
$e^{-S(y-u)^2/2}P(\{u\})$, the tail probability of $E_u>v$ is at most
$\min(1,2e^{A-v})$. Its mean is at most $A+\log 2+1$.
By \eqref{eq:den}, Cauchy--Schwarz and $S\ge|s|/2$,
\begin{equation}\label{eq:dist}
 \sqrt{|s|}\,|\mu_P-y|\le\poly(A)(1+\sqrt S\,d).
\end{equation}
For a nearest site $u_*$, expand \eqref{eq:risk} in powers of $u-u_*$.
Cauchy--Schwarz in the numerator and \eqref{eq:den} in the denominator give
\[
 |R_P|\le\poly(A)\int (u-u_*)^2 e^{-S(y-u)^2/2}\dd P(u).
\]
For $u\ne u_*$ one has $|u-u_*|\le 2|y-u|$ and $|y-u|\ge\rho/2$.
Retaining half the Gaussian exponent for integration in $y$ yields
\eqref{eq:spacing}.

For the interaction term, expansion of the square gives
\[
 R_P-\sum_j R_{P_j}
   =\sum_{j<k}\frac{D_{P_j}D_{P_k}}{D_P}
                   (\mu_{P_j}-\mu_{P_k})^2 .
\]
Where the nearest-site distances satisfy $d_j\ge d_k$, one has
$d_j\ge D_0/2$ and the quotient in modulus is at most
$C A D_{P_j}(S,y)$. By \eqref{eq:dist}, after multiplication by $|s|$
the squared difference is bounded by $\poly(A)(1+S d_j^2)$.
Every site $u$ of group $j$ satisfies $|y-u|\ge d_j$.
Integrating the resulting Gaussian tail as above, then interchanging
$j,k$ on the other region, proves \eqref{eq:interact}.

For local cancellation we use \cite[(2.9)]{lb},
\begin{equation}\label{eq:var}
 R_P-R_Q=\int(u-\mu_P)(u-\mu_Q)e^{-s(y-u)^2/2}\dd(P-Q)(u).
\end{equation}
For the integral against $P$, replacing $\mu_Q$ by $\mu_P$ leaves
the value unchanged because the weighted first central moment vanishes.
The same argument applies to $Q$. In pair $j$ use the variables
\[
 v=\sqrt{|s|}(y-a_j),\quad w=\sqrt{|s|}(u-a_j),\quad
 \xi_T=\sqrt{|s|}(\mu_T-a_j)\quad(T=P,Q).
\]
Both nearest-site distances are at most $|y-a_j|+D$, so
$|\xi_T|\le\poly(A)(1+|v|)$ by \eqref{eq:dist}.
After multiplying the integrand of \eqref{eq:var} by $|s|$ we obtain
\begin{equation}\label{eq:taylor}
 (w-\xi_P)(w-\xi_Q)\exp\{-s(v-w)^2/(2|s|)\}.
\end{equation}
Holding the two means fixed, the $m$th derivative in $w$ on $|w|\le1$
is bounded by $C_m\poly(A)(1+|v|)^{m+2}e^{-c v^2}$.
The Taylor polynomial through degree $m-1$ integrates to zero against
$P_j-Q_j$. Use $|w|\le\sqrt{|s|}D$ in the remainder and
$\sqrt{|s|}\dd y=\dd v$ in \eqref{eq:int}. Summing yields \eqref{eq:cancel}.
\end{proof}

For later use, the proof of \eqref{eq:cancel} for a single pair on
$[-m,m]$ needs only $S\ge|s|/2$ and bounded posterior means when
$|s|\le m^{-2}$. In that case $|\xi_T|$ is bounded with center zero
and the polynomial in $A$ can be omitted. We use this observation
on a wider sector in Section~\ref{sec:atom}.

\subsection{The cost of shifting the Fourier integral}
For $f$ holomorphic near the strip $|\im z|\le\theta_A$, suppose
$e^{\eta x}|f(x+iy)|$ tends to zero at both ends uniformly in $y$ and
is integrable on each horizontal line. Shifting to
$y=-\theta_A\sgn u$ for $u\ne0$ gives, as in \cite[(2.10)]{lb},
\begin{equation}\label{eq:shift}
 |\widehat f(u+i\eta)|
 \le e^{-\theta_A|u|}\max_{\pm}\int_\R e^{\eta x}
                    |f(x\pm i\theta_A)|\dd x,\qquad
 \sup_u W(u)e^{-\theta_A|u|}=e^{\pi/\theta_A}.
\end{equation}
At $u=0$ either boundary works. The last equality follows by completing
the square in $\sqrt{|u|}$. In particular $e^{\pi/\theta_A}=e^{A+4}A^{10}$.
On any fixed finite support with positive weights bounded below and total
mass at most two, $\Gnorm{b_P}$ is uniformly bounded. Indeed
\eqref{eq:den} bounds the means, so \eqref{eq:int} gives $B_P(s)=O(|s|)$
at zero. Use \eqref{eq:spacing} at infinity and \eqref{eq:shift}
with fixed $A$. For a single site the profile vanishes.

\subsection{Approximation with short translations}\label{sec:short}
For an even $m\ge10^6$ and $L>0$, recall $\ell=10^6L/m$.
Write $\rho(P)$ for the minimum spacing of a finitely supported
positive measure $P$, with $\rho(P)=\infty$ for one site. We require
\begin{equation}\label{eq:geo}
 \operatorname{supp}P\subset[-e^{\ell/3000},e^{\ell/3000}],\qquad
 \rho(P)\ge e^{-\ell/3000},\qquad
 \min_{u\in\operatorname{supp}P}P(\{u\})\ge e^{-5L}.
\end{equation}

\begin{lem}[Short translations]\label{lem:approx}
Let $P,Q$ satisfy \eqref{eq:geo}, have common mass in $[1,2]$ and
agree in degrees $0,\ldots,m-1$. If $f=b_P-b_Q$ satisfies
$\Gnorm f\le e^{-L}$, then, for $L$ sufficiently large depending only on
$m$, there exist $n\le C_mL^5$ pairs of probability laws $(A_r,C_r)$
and real numbers $w_r,v_r$ such that
\begin{align}
 |v_r|&\le\ell/10,\qquad |w_r|\ge e^{-2000L},\qquad
 \sum_{r=1}^n|w_r|\le e^{-0.9L},\label{eq:approxsize}\\
 \left\|f+\sum_{r=1}^n w_r(b_{A_r}-b_{C_r})(\,\cdot-v_r)\right\|_{\mathcal G}
 &\le e^{-1500L}.\label{eq:approx}
\end{align}
Each pair agrees in degrees $0,\ldots,m-1$. The laws are supported on
integers in $[-m,m]$ and their nonzero atom weights are at least $e^{-1000L}$.
The sum may be empty.
\end{lem}

The counterpart in \cite[Lemma~10]{lb} uses $m=10^6$ and $|v_r|\le L/10$.
The bound $\ell/10$ in \eqref{eq:approxsize} decreases relative to $L$
as $m$ increases. We prove this lemma in Sections~\ref{sec:Fourier}
and~\ref{sec:atom}.

\section{A simultaneous correction of the curves and the next moment}\label{sec:step}
Call a family $P_1,\ldots,P_K$ admissible at $(m,L)$ if $K\le L$,
the measures are symmetric and satisfy \eqref{eq:geo}, and
\begin{equation}\label{eq:admiss}
 \begin{gathered}
 1\le |P_1|=\cdots=|P_K|\le3/2,\qquad
 \int u^k\dd(P_i-P_1)(u)=0\quad(0\le k<m),\\
 \Gnorm{b_{P_i}-b_{P_1}}\le e^{-L}\qquad(1\le i\le K).
 \end{gathered}
\end{equation}
Here and below, moment degrees $k$ are nonnegative integers.

\begin{prop}\label{prop:step}
For each even $m\ge10^6$ and sufficiently large $L$, every admissible
family has $2K$ extensions $P'_{i,\sigma}\ge P_i$,
$1\le i\le K$, $\sigma\in\{-1,1\}$, with common mass. Each increment has
mass at most $e^{-0.8L}$ and is supported where
$e^{\ell/4}\le |u|\le e^{0.27\ell}$. The two extensions of a given
measure have different weights at a new site.
If the new mass is at most $3/2$, the extended family is admissible
at $(m',1000L)$ for either $m'=m$ or $m'=m+2$.
\end{prop}

\subsection{Construction of the extensions}
For $c,a>0$ and a measure $A$ let $F_{c,a}(A)$ be the average of its
images under $u\mapsto c+au$ and $u\mapsto-c-au$.
For a probability law $A$, the two copies in $wF_{c,a}(A)$ have mass
$w/2$ each. Their individual profiles sum to $w b_A(\cdot+2\log a)$
by \eqref{eq:scale}. We account for interactions between copies in
Section~\ref{sec:stepbound}.

\step{Approximate each difference from $P_1$}
For each $i=2,\ldots,K$ apply Lemma~\ref{lem:approx} to $b_{P_i}-b_{P_1}$.
Index all the terms consecutively by $r=1,\ldots,n$. Let $i(r)$ be
the measure whose approximation uses term $r$. Interchanging $A_r,C_r$
when $w_r<0$, we can take all $w_r>0$. Define
\begin{equation}\label{eq:initial}
 \begin{gathered}
 c_r=3r e^{\ell/4}\quad(1\le r\le n+2),\qquad a_r=e^{-v_r/2}\quad(r\le n),\\
 U_{ir}=\begin{cases}A_r&i=i(r),\\ C_r&i\ne i(r),\end{cases}
 \qquad \widetilde P_i=P_i+\sum_{r=1}^n w_rF_{c_r,a_r}(U_{ir}).
 \end{gathered}
\end{equation}
The reference receives $C_r$ for every $r$. Thus all terms with $i(r)\ne i$
cancel in a comparison of the individual profiles for $i$ and $1$.
When $K=1$ take $n=0$.

\step{Correct degree $m$}
For an even integer $d\ge2$ set
\begin{equation}\label{eq:finite}
 D_d=\frac1{d+1}\sum_{j=0}^d\delta_j,\qquad
 S_d=\frac1{d!}\sum_{j=0}^d(-1)^{d-j}\binom dj\delta_j,\qquad
 \beta_d=\min\left\{1,\frac{d!}{2^{d+1}(d+1)}\right\}.
\end{equation}
We use the probability laws $D_d+tS_d$, $|t|\le\beta_d$.
Indeed $\int e^{zu}\dd S_d(u)=(e^z-1)^d/d!$, whence
\begin{equation}\label{eq:fdmom}
 \int u^k\dd S_d(u)=0\quad(k<d),\qquad
 \int u^d\dd S_d(u)=1 .
\end{equation}
The choice of $\beta_d$ and $\binom dj\le2^d$ give each site weight at
least $1/(2(d+1))$. Write
\begin{equation}\label{eq:params}
 \Delta_i=\int u^m\dd(\widetilde P_i-\widetilde P_1)(u),\quad
 \delta=e^{-2000L},\quad a=e^{0.08\ell},\quad
 t_i=-\frac{\Delta_i}{\delta a^m}.
\end{equation}
The group at $c_{n+1}$ will use $D_m+t_iS_m$. We verify $|t_i|\le\beta_m$
below.

\step{Distinguish the two extensions}
Use the same final pair of centers for the entire family. Set
\begin{equation}\label{eq:child}
 P'_{i,\sigma}=\widetilde P_i
 +\delta F_{c_{n+1},a}(D_m+t_iS_m)
 +\delta F_{c_{n+2},1}(D_{m+2}+\sigma\beta_{m+2}S_{m+2}).
\end{equation}
The last term records $\sigma$ in the weight at $c_{n+2}$.
We use $P'_{1,1}$ as the new reference.

\subsection{Verification of the construction}\label{sec:stepbound}
\begin{proof}[Proof of Proposition~\ref{prop:step}]
We first check positivity and the moment conditions in \eqref{eq:child}.
We then check the geometry of the supports, which is needed to bound the
difference between the actual profile and the sum of individual profiles.

\step{Positivity and moments}
For any finite signed measure $T$ used in the construction,
\begin{equation}\label{eq:binom}
 \int x^k\dd F_{c,a}(T)(x)=
 \frac{1+(-1)^k}{2}
 \sum_{h=0}^k\binom kh c^{k-h}a^h\int u^h\dd T(u).
\end{equation}
Every $U_{ir}-U_{1r}$ annihilates degrees below $m$.
Thus $\widetilde P_i$ and $\widetilde P_1$ agree in those degrees.
At degree $m$ only the term $h=m$ in \eqref{eq:binom} survives,
so no power of $c_r$ enters the difference. Since $a_r\le e^{\ell/20}$,
\begin{align}
 |\Delta_i|&\le 4 e^{m\ell/3000}
   +\sum_{r:\,i(r)=i}2 w_r a_r^m m^m \notag\\
 &\le 4 e^{m\ell/3000}+2e^{-0.9L}m^m e^{m\ell/20}
 \le e^{60000L}.\label{eq:cap}
\end{align}
We used \eqref{eq:geo} for the old measures, \eqref{eq:approxsize} for
the terms associated with $i$, and $m\ell=10^6L$ with $m$ fixed.
Now $\delta a^m=e^{78000L}$, so $|t_i|\le e^{-18000L}\le\beta_m$
for large $L$. In particular the increments are positive.
Since $t_1=0$, \eqref{eq:fdmom} and \eqref{eq:binom} give the corrected
difference $\Delta_i+\delta a^m t_i=0$. The final term of \eqref{eq:child}
contributes the same moments through degree $m+1$ to every extension.
All odd moments vanish by symmetry. Thus all degrees below $m+2$ agree.

\step{Mass and separation}
By \eqref{eq:approxsize}, $n\le C_m L^6$ and the mass increment is
$\sum_r w_r+2\delta\le Le^{-0.9L}+2\delta\le e^{-0.8L}$. Each new
ordinary site in \eqref{eq:initial} has mass at least
$e^{-2000L}e^{-1000L}/2$. The two final pairs have individual atom weights
at least $\delta/(4(m+3))$. Together with \eqref{eq:geo} these bounds give
minimum mass $e^{-5000L}$ or greater.

Treat the old measure as one group centered at zero and each translated
or reflected copy as one group. Their radii about the specified centers
are bounded by
\[
 \max\{e^{\ell/3000},(m+2)e^{0.08\ell}\}\le D=e^{0.09\ell}.
\]
Distinct groups therefore have gap at least $3e^{\ell/4}-2D\ge e^{\ell/4}$.
The new sites satisfy $e^{\ell/4}\le|u|\le3(n+2)e^{\ell/4}+D\le e^{0.27\ell}$.
The minimum spacing is at least $e^{-0.06\ell}$ by \eqref{eq:geo} and
$a_r\ge e^{-\ell/20}$. In particular the difference in the weights
of the two extensions at $c_{n+2}$ equals $\delta\beta_{m+2}/(m+2)!>0$.
For $L'=1000L$, $m'\in\{m,m+2\}$ and $\ell'=10^6L'/m'$,
\begin{equation}\label{eq:grow}
 \ell'/3000=\frac{m}{3m'}\ell>0.32\ell,\qquad \ell'\ge999\ell.
\end{equation}
This proves \eqref{eq:geo} at the new scale and $2K\le L'$.

\step{The sum of individual profiles}
For an extension $P'$ with groups $P'_j$ put
$\mathcal S(P')=\sum_j b_{P'_j}$. With $Q'=P'_{1,1}$ and $P'=P'_{i,\sigma}$,
the contribution of \eqref{eq:initial} to $\mathcal S(P')-\mathcal S(Q')$
is exactly
\[
 b_{P_i}-b_{P_1}+\sum_{r:\,i(r)=i} w_r(b_{A_r}-b_{C_r})(\cdot-v_r).
\]
It vanishes for $i=1$ and has norm at most $e^{-1500L}$ otherwise.
Before translation and dilation the last two laws in \eqref{eq:child}
have fixed supports and weights bounded below in terms of $m$.
By \eqref{eq:scale} and the bound following \eqref{eq:shift},
\begin{equation}\label{eq:separate}
 \Gnorm{\mathcal S(P')-\mathcal S(Q')}\le e^{-1500L}+C_m e^{-2000L}.
\end{equation}

\step{Interaction between groups}
Set $H_*=b_{P'}-b_{Q'}-\mathcal S(P')+\mathcal S(Q')$.
For $z=x+iy$ with $|y|\le\theta_A$, $A=5000L$, put $s=e^z$.
All groups and full measures satisfy Lemma~\ref{lem:sector}, since the
new mass is at most $3/2+e^{-0.8L}<2$.
When $x\le-\ell/3$ we have $|s|D^2\le1$. Each pair of corresponding
groups agrees through degree $m-1$, including each reflected copy
separately by the binomial formula. Apply \eqref{eq:cancel} once to the
two full measures and then to each pair. The sum of variation norms
is at most $|P'|+|Q'|$, so
\begin{align*}
 \int_{-\infty}^{-\ell/3}|H_*(x+iy)|\dd x
 &\le C_m\poly(L)\int_{-\infty}^{-\ell/3}e^{m(x/2+0.09\ell)}\dd x\\
 &\le C_m\poly(L)e^{-m(1/6-0.09)\ell}\le e^{-70000L}.
\end{align*}
For $x\ge-\ell/3$ use \eqref{eq:interact} for $P'$ and $Q'$ separately
with $D_0=e^{\ell/4}$. Substitution of $v=e^{x+\ell/2}$ gives
\[
 \int_{-\ell/3}^{\infty}|H_*(x+iy)|\dd x
 \le C_m\poly(L)\int_{e^{\ell/6}}^\infty e^{-cv}\frac{\dd v}{v}
 \le e^{-70000L}.
\]
Both pointwise bounds give uniform decay at the corresponding end.
By \eqref{eq:shift}, $\Gnorm{H_*}\le 2e^{\pi/\theta_A-70000L}
\le e^{-2000L}$. Adding this to \eqref{eq:separate} gives
$\Gnorm{b_{P'}-b_{Q'}}\le e^{-1000L}$ as required.
\end{proof}

\section{Passage to the limit}\label{sec:limit}
\begin{proof}[Proof of Theorem~\ref{th:main} assuming Lemma~\ref{lem:approx}]
For each even $m\ge10^6$, choose a threshold $T_m\ge m^2$ sufficient
for Proposition~\ref{prop:step}. Put $m_0=10^6$, $L_j=1000^jL_0$ and
choose $L_0\ge T_{m_0}$ large enough that
$\sum_{j\ge0}e^{-0.8L_j}<1/2$. Start with
$P_{\varnothing}=(\delta_{-1}+\delta_1)/2$ and set
\begin{equation}\label{eq:sched}
 m_{j+1}=
 \begin{cases}
 m_j+2 & L_{j+1}\ge T_{m_j+2},\\
 m_j & L_{j+1}<T_{m_j+2}.
 \end{cases}
\end{equation}
Label the two extensions in \eqref{eq:child} by $0$ and $1$.
The family at level $j$ consists of the $2^j$ measures $P_\alpha$
indexed by binary words of length $j$. Equation~\eqref{eq:sched}
ensures $L_j\ge T_{m_j}$ by induction. The total mass added along any
path is less than $1/2$, so Proposition~\ref{prop:step} applies at every
step. If $m_j$ were bounded, it would be eventually constant, contradicting
\eqref{eq:sched} because $L_j$ tends to infinity. Thus $m_j\to\infty$.

\step{Limits of the measures and their moments}
For a binary sequence $\omega$ write $\omega|j$ for its first $j$
digits. The measures $P_{\omega|j}$ increase to a finite symmetric measure
$P_\omega$ whose mass $M$ is common to all paths. With $q_j=m_j/10^6$
and $\ell_j=L_j/q_j$, Proposition~\ref{prop:step} gives for all $p>0$
\begin{equation}\label{eq:mom}
 \int |u|^p\dd(P_{\omega|j+1}-P_{\omega|j})(u)
 \le e^{-0.8L_j}e^{0.27p\ell_j}
 =\exp\{(-0.8+0.27p/q_j)L_j\}.
\end{equation}
For each fixed $p$ the right side is at most $e^{-0.4L_j}$ for all
sufficiently large $j$, uniformly in $\omega$. Hence the absolute
moments of each order are uniformly bounded. For any integer $k$ all
measures at level $j$ agree in degree $k$ once $m_j>k$. By absolute
convergence the limiting moments also agree.

Two paths first differing at the step from $j$ to $j+1$ assign different
masses to the site $c_{n+2}$ of that step. By \eqref{eq:grow} every
later addition has absolute location at least
$e^{\ell_{j+1}/4}>e^{0.27\ell_j}$, so the difference persists.
The same separation implies local finiteness of each support.
The last group in \eqref{eq:child} has positive mass at every level,
so the supports are unbounded.

\step{Limits of the risks}
Fix any $s>0$. The minimum in \eqref{eq:int} is nondecreasing as
$P_{\omega|j}$ increases, since the integrand of the loss is nonnegative
for each candidate $t$. For each $y$, the three integrals in \eqref{eq:risk}
converge by dominated convergence with respect to $P_\omega$,
using $1+u^2$ as a bound. Since $D_{P_\omega}>0$, the quotient converges,
which identifies the limit of the minima. Monotone convergence in $y$ gives
\[
 B_{P_{\omega|j}}(s)\ \uparrow\ B_{P_\omega}(s).
\]
By \eqref{eq:admiss} and Fourier inversion, for any two paths
\[
 |B_{P_{\omega|j}}(s)-B_{P_{\nu|j}}(s)|
 \le \frac{\|W^{-1}\|_1}{2\pi}\,2e^{-L_j}.
\]
Passing to the limit and dividing by $s$ proves equality of the risks at
every $s>0$. At zero they equal the common second moment by symmetry.
Let $\sigma^2=M^{-1}\int u^2\dd P_\omega(u)>0$, where positivity follows
from the original atoms at $\pm1$. If $U_\omega\sim P_\omega/M$ and
$X_\omega=U_\omega/\sigma$, then by \eqref{eq:scale}
\[
 \MM_{X_\omega}(s)=\frac1{M\sigma^2}\MM_{P_\omega}(s/\sigma^2).
\]
The common rescaling preserves distinctness, local finiteness and equality
of the moments, as well as the uniform bounds from \eqref{eq:mom}. This proves the discrete assertion.

\step{Densities near the standard Gaussian}
For $0<b<1$, take a standard Gaussian $G'$ independent of $(X_\omega,G)$
and put $Y_\omega=\sqrt b\,X_\omega+\sqrt{1-b}\,G'$.
Let $Z=\sqrt s\,Y_\omega+G$ and $D=1+(1-b)s$. Conditional Gaussian
regression gives
\[
 \E[Y_\omega\mid X_\omega,Z]
   =\frac{\sqrt b\,X_\omega+(1-b)\sqrt s\,Z}{D},
 \qquad \Var(Y_\omega\mid X_\omega,Z)=\frac{1-b}{D}.
\]
Given $X_\omega$, $Z/\sqrt D$ has variance one and mean
$\sqrt{bs/D}\,X_\omega$. Applying the conditional variance formula,
as in \cite[(3.3)]{lb}, yields
\begin{equation}\label{eq:smooth}
 \MM_{Y_\omega}(s)=\frac{1-b}{D}+\frac{b}{D^2}\MM_{X_\omega}(bs/D).
\end{equation}
The binomial formula and independence give the common moments, including
variance one. The bounds on absolute moments follow from the common even
moments by H\"older's inequality. Distinctness follows by cancelling the nonvanishing factor
$e^{-(1-b)t^2/2}$ in the characteristic functions and using $b>0$.

For $v>0$ let $\phi_v$ denote the $\N(0,v)$ density. The density
$p_{\omega,b}(x)=\E\phi_{1-b}(x-\sqrt b\,X_\omega)$ is strictly positive.
For complex $z$ the integrand has modulus at most
$(2\pi(1-b))^{-1/2}\exp\{(\im z)^2/(2(1-b))\}$. Uniform domination
on compact sets gives the entire extension. For integers $k,r\ge0$,
the inequality $1+|x|\le(1+|x-t|)(1+|t|)$ gives
\[
 \sup_x(1+|x|)^r|p_{\omega,b}^{(k)}(x)|
 \le \E(1+\sqrt b\,|X_\omega|)^r\,
       \sup_y(1+|y|)^r|\phi_{1-b}^{(k)}(y)|<\infty.
\]
Thus each density is Schwartz. Finally the fundamental theorem of calculus
for translates and $\E |X_\omega|\le1$ give
\[
 \sup_\omega\|p_{\omega,b}-\phi_1\|_1
 \le \sqrt b\,\|\phi'_{1-b}\|_1+\|\phi_{1-b}-\phi_1\|_1
 \longrightarrow0\qquad (b\downarrow0).
\]
The derivative norm is bounded for $b\le1/2$, and the second term tends
to zero by dominated convergence. Total variation is half the $L^1$
distance, so one choice of $b>0$ works for the whole family.
\end{proof}
\section{Short shifts from an expanding frequency strip}\label{sec:Fourier}
To prove Lemma~\ref{lem:approx}, we approximate $-\widehat f(u)$ by a
finite sum of transforms multiplied by $e^{-ivu}$ with $|v|\le\ell/10$.
The factor $e^{-ivu}$ implements translation by $v$ in \eqref{eq:prof}.
Following \cite[Section~6]{lb}, we divide locally by transforms that stay
away from zero on prescribed rectangles. We use a Fourier series with
a smooth cutoff to truncate the translations. The height of the
rectangles grows with $m$ so that the truncation retains exponential
accuracy in $L$.

\subsection{Transform estimates}
With $q$ as in \eqref{eq:scales}, fix
\[
 H=10^5 q,\qquad D=2.4H,\qquad K_0=2.5H=m/4 .
\]
For $f$ as in Lemma~\ref{lem:approx} we have
\begin{equation}\label{eq:source}
 |\widehat f(u+i\eta)|\le e^{100L-\pi|u|/(6L)}
                           \qquad (|\eta|\le H),
\end{equation}
with holomorphy in an open neighborhood of the strip. To check the change of scale in \cite[(4.2)]{lb}, split the
$x$ integral in \eqref{eq:shift} at $x=\pm 2\ell/3000$, with $A=5L$.
On the middle interval use \eqref{eq:spacing} with $\rho=0$. On the
left use \eqref{eq:cancel} with radius $e^{\ell/3000}$ and one pair.
On the right use \eqref{eq:spacing} with $\rho=e^{-\ell/3000}$.
More explicitly, putting $x_0=2\ell/3000$ gives, for $|y|\le\theta_{5L}$,
\[
 |f(x+iy)|\le C_m\poly(L)
 \begin{cases}
   e^{m(x+x_0)/2}, & x<-x_0,\\
   1, & |x|\le x_0,\\
   \exp(-e^{x-x_0}/128),& x>x_0.
 \end{cases}
\]
Integrating with weight $e^{\eta x}$ for $|\eta|\le H+1$ gives a bound of
$C_m\poly(L)\exp(2(H+2)\ell/3000)$, since $m/2>H+2$.
This is below $e^{100L}$ eventually, and $\theta_{5L}\ge\pi/(6L)$.
In particular
\begin{equation}\label{eq:sourceTail}
 W(u)|\widehat f(u)|\le e^{-4000L}\qquad
          (|u|\ge 30000 L^2).
\end{equation}

The next lemma extends the estimates in \cite[(4.1), (4.3) and (4.4)]{lb}
to the fixed order $m$ in the current step.
\begin{lem}[Central-site estimates at fixed order]\label{lem:atom}
For each even $m\ge10^6$, there are pairs $A_N,C_N$ of probability
laws on integer sites in $[-m,m]$, for all sufficiently large real $N$.
They match through degree $m-1$ and have minimum nonzero mass at least
$c_m e^{-N}$. Write $T_N=b_{A_N}-b_{C_N}$ and $t_N=\widehat T_N$.
The transforms are holomorphic around $|\im z|\le K_0$. For some $C,J$
depending only on this fixed order,
\begin{align}
 |t_N(u+i\eta)|&\le C N^J e^{-N}
              \exp\big(-\pi |u|/(N+C\log N)\big)
                &&(|\eta|\le K_0),\label{eq:upper}\\
 |t_N(u+i\eta)|&\ge N^{-J} e^{-2N}
                &&(|u-N^2/\pi|\le K_0,\ |\eta|\le K_0).
                    \label{eq:lower}
\end{align}
For each compact rectangle in the strip and every sufficiently large
lower threshold $N_0$, one can choose two fixed parameters above $N_0$
and complex constants so that the corresponding linear combination of
transforms has no zeros on the rectangle.
\end{lem}
\noindent
We prove Lemma~\ref{lem:atom} in Section~\ref{sec:atom}.

\subsection{Local inversion}
Let $N_0$ be a sufficiently large fixed lower threshold in
Lemma~\ref{lem:atom}. For each integer $|j|\le 60000L^2$ use
\[
 R_j=\{z:|\re z-j|\le D,\ |\im z|\le H\}.
\]
For each $j$ there are $d_j\in\{1,2\}$ functions $a_{jr}$, $1\le r\le d_j$,
holomorphic near $R_j$, and parameters $N_{jr}\in[N_0,500L]$ such that
\begin{equation}\label{eq:inverse}
 \sum_r a_{jr}t_{N_{jr}}=1,\qquad
 \sup_{R_j}|a_{jr}|\le W(j)e^{L/100}.
\end{equation}
When $|j|\ge N_0^2/\pi$ take $N=\sqrt{\pi |j|}$ and the reciprocal of $t_N$.
This is valid since $D,H\le K_0$ and $N\le\sqrt{60000\pi}\,L<500L$.
Use \eqref{eq:lower} and $t_N(-\bar z)=\overline{t_N(z)}$.
The polynomial loss fits in $e^{L/100}$ for sufficiently large $L$.
The bounded range of $j$ is covered by a single fixed rectangle and the
last part of Lemma~\ref{lem:atom}. Divide the constant coefficients by
the nonzero combination. The bounds are uniform in $j$ at this fixed $m$.
From \eqref{eq:upper}, for $N_0\le N\le500L$,
\begin{equation}\label{eq:tails}
 W(u)|t_N(u)|\le e^{L/100}\ \ (u\in\R),\qquad
 W(u)|t_N(u)|\le e^{-4000L}\ \ (|u|\ge4\cdot10^6L^2).
\end{equation}
For the first estimate maximize $2\sqrt{\pi |u|}-\pi |u|/(N+C\log N)$.
For the second use $N+C\log N\le520L$ for large $L$. To see the
numerical margins here and in \eqref{eq:sourceTail}, let $t=|u|/L^2$.
The functions $2\sqrt{\pi t}-\pi t/a$ decrease for $t>a^2/\pi$, and
\[
 100+2\sqrt{30000\pi}-30000\pi/6<-4000,\qquad
 2\sqrt{4\cdot10^6\pi}-4\cdot10^6\pi/520<-4001.
\]

\subsection{Localization and Fourier truncation}
Write $\alpha=1500/H^2$ and define
\[
 \chi_j(z)=\sqrt{\alpha L/\pi}\int_j^{j+1}
                        e^{-\alpha L(z-v)^2}\dd v,\qquad
 g_{jr}(z)=\chi_j(z)\widehat f(z)a_{jr}(z).
\]
For real $u$, the $\chi_j(u)$ are nonnegative and sum to one over
$j\in\mathbb Z$. For $|u|\le30000L^2$ the intervals omitted by restricting
to $|j|\le60000L^2$ are at distance at least $29000L^2$ from $u$ for large
$L$. Their Gaussian mass is at most $e^{-3000L}$, since $\alpha$ is fixed.
For $z=x+iy$ one has $|\chi_j(z)|\le e^{\alpha Ly^2}\chi_j(x)$,
which is at most $e^{1500L}$ in $R_j$.
For $|\re z-j|\ge D-3$ in that rectangle the logarithm of the same bound
improves to $-\,\alpha L((D-4)^2-H^2)+O_m(\log L)\le-7000L$.
Combining this with \eqref{eq:source}, \eqref{eq:inverse},
$W(j)\le e^{900L}$, and the original real-axis bound
$\Gnorm f\le e^{-L}$ shows that each $g=g_{jr}$ obeys
\begin{align}
 |g(u)|&\le e^{-0.97L} &&(u\in R_j\cap\R),\label{eq:realg}\\
 |g(z)|&\le e^{3000L} &&(z\in R_j),\label{eq:bulkg}\\
 |g(z)|&\le e^{-5000L} &&(z\in R_j,\ |\re z-j|\ge D-3).\label{eq:edgeg}
\end{align}
For \eqref{eq:realg} use $W(j)/W(u)\le W(D)$, a constant at fixed $m$.

Choose a smooth real function $\psi_j$ valued in $[0,1]$, one for
$|u-j|\le D-2$ and zero for $|u-j|\ge D-1$. Take translates of one cutoff with bounded
derivatives through order three. Periodize $h(u)=\psi_j(u)g(u)$, extended by zero,
with period $P_*=10^7L^2$. Its support on the central period is strictly
inside that period. Write $v_k=2\pi k/P_*$ and
\[
 c_k=P_*^{-1}\int_{-P_*/2}^{P_*/2} h(u)e^{iv_ku}\dd u .
\]
All coefficients have absolute value at most $e^{-0.97L}$. We next bound the sum over $|v_k|>\ell/10$.

For $v=v_k\ne0$ integrate by parts twice and shift the integral of
$h''(u)e^{ivu}$ to height $y_0=0.9H\sgn(v)$. The cutoff is not
holomorphic. To include its error explicitly, extend $h''$ by
\[
 B(x,y)=\sum_{a=0}^2\binom2a\psi_j^{(a)}(x)g^{(2-a)}(x+iy)
\]
for $|x-j|<D$ and set $B=0$ elsewhere. By Cauchy's formula on discs
of radius $1/2$, throughout $|y|\le0.9H$ we have
$|B|\le C_m e^{3000L}$ and
$|(\partial_y-i\partial_x)B|\le C_m e^{-5000L}$.
In fact the latter derivative hits only the cutoff, where the discs
lie in the region of \eqref{eq:edgeg}. Put
$F_v(y)=\int_\R B(x,y)e^{iv(x+iy)}\dd x$.
Integrating the $x$ derivative of the product over $\R$ gives zero. Hence
\[
 F_v'(y)=\int_\R(\partial_y-i\partial_x)B(x,y)e^{iv(x+iy)}\dd x,\qquad
 P_*c_k=-F_v(0)/v^2.
\]
Since $vy\ge0$ between $0$ and $y_0$, integration of this identity yields
\begin{equation}\label{eq:tailc}
 |c_k|\le\frac{C_m}{P_*v_k^2}
       \left(e^{3000L-0.9H|v_k|}+e^{-5000L}\right).
\end{equation}
Put $Y=\ell/10$. Since $0.9HY=9000L$ and
$\sum_{|v_k|>Y}(P_*v_k^2)^{-1}=O(1/Y)$, the discarded series has
supremum norm at most $e^{-4000L}$ for large $L$.
The smooth periodic function equals its absolutely convergent Fourier
series. Restoring indices, put
\[
 E_{jr}(u)=\sum_{|v_k|\le Y} c_{jrk}e^{-iv_ku}.
\]
There are at most $1+P_*Y/\pi=O_m(L^3)$ terms for each $(j,r)$. On
the central period $|u|\le P_*/2$, \eqref{eq:tailc} gives
\begin{equation}\label{eq:trunc}
 |E_{jr}(u)-\psi_j(u)g_{jr}(u)|\le e^{-4000L},
\end{equation}
with the product interpreted as zero off the cutoff support.

\begin{proof}[Proof of Lemma~\ref{lem:approx} assuming Lemma~\ref{lem:atom}]
Define the approximant and its aggregate cutoff by
\[
 S(u)=\sum_{j,r}E_{jr}(u)t_{N_{jr}}(u),\qquad
 \chi(u)=\sum_j\psi_j(u)\chi_j(u).
\]
By \eqref{eq:inverse}, the sum with
$E_{jr}$ replaced by $\psi_jg_{jr}$ equals $\chi\widehat f$.
On $|u|\le 4\cdot10^6L^2<P_*/2$, \eqref{eq:tails} and \eqref{eq:trunc}
therefore give
\[
 W(u)|S(u)-\widehat f(u)|
 \le C_mL^2 e^{-4000L+L/100}
     +(1-\chi(u))W(u)|\widehat f(u)|.
\]
If $|u|\le30000L^2$, the Gaussian tail for omitted intervals and the
bound $\chi_j(u)\le e^{-7000L}$ wherever $\psi_j(u)\ne1$ give
$1-\chi(u)\le e^{-3000L}+C_mL^2e^{-7000L}$.
For larger $|u|$ use $0\le\chi\le1$ and \eqref{eq:sourceTail}.
Outside $|u|\le 4\cdot10^6 L^2$ the second part of \eqref{eq:tails}
controls every copy of the periodic functions, since
\begin{equation}\label{eq:sumcoef}
 \sum_{j,r,k}|c_{jrk}|\le C_mL^5 e^{-0.97L}\le e^{-0.95L}
\end{equation}
for the retained terms. These estimates imply
$\sup_u W(u)|S(u)-\widehat f(u)|\le e^{-2500L}$.

Replace $-S(u)$ by $-(S(u)+\overline{S(-u)})/2$.
Since $f,T_N$ are real on $\R$ and $W$ is even, the error bound is
preserved and the coefficients become $-\re c_{jrk}$.
Drop those of modulus less than $e^{-2000L}$.
By \eqref{eq:tails} the additional weighted error is at most
$C_mL^5 e^{-2000L+L/100}$, giving \eqref{eq:approx}. The retained
coefficients and translations satisfy \eqref{eq:approxsize} by
\eqref{eq:sumcoef} and the choice of $Y$. The atom weight bound follows
from $c_m e^{-N_{jr}}\ge c_m e^{-500L}\ge e^{-1000L}$.
\end{proof}

\section{Transforms of a pair obtained by adding a central atom}\label{sec:atom}
We prove Lemma~\ref{lem:atom}. The argument in \cite[Sections~4--5]{lb}
uses one fixed order and a specific set of sites. Here we use symmetric
sites and prove the estimates for each even $m\ge10^6$. We give the
contour estimates in detail because the required width $K_0=m/4$ can be
arbitrarily large from one step to the next.

\subsection{The pair and the upper bound}
Let $P_0$ be uniform on the $m$ sites $\{\pm1,\ldots,\pm m/2\}$.
Translate $S_m$ from \eqref{eq:finite} by $-m/2$ and call the resulting
measure $S_m^0$. Put
\[
 V=\delta_0-\frac{S_m^0}{S_m^0(\{0\})},\qquad
 a_0=2/m,\qquad \tau_N=a_0 e^{-N}.
\]
The measure $V$ has no mass at zero, and each coefficient has absolute
value at most one because the central binomial coefficient is maximal.
Equation~\eqref{eq:fdmom} implies that $V$ integrates any polynomial of
degree less than $m$ to its value at zero. Set
\begin{equation}\label{eq:sites}
 P_N=P_0+\tau_N\delta_0,\qquad Q_N=P_0+\tau_N V,\qquad
 A_N=\frac{P_N}{1+\tau_N},\quad C_N=\frac{Q_N}{1+\tau_N}.
\end{equation}
For large $N$ each nonzero site of $P_0$ retains mass at least $1/(2m)$
in $Q_N$. Hence the normalized pair has the required moments and weight
bounds. In the rest of the proof let
\begin{equation}\label{eq:mellin}
 t_N^*(\zeta)=(1+\tau_N)t_N(\zeta)
  =\int_0^\infty s^{-1-i\zeta}(B_{P_N}(s)-B_{Q_N}(s))\dd s .
\end{equation}
The last equality follows from $s=e^x$. We keep the difference inside
the integral, since the individual transforms need not converge when
$\im\zeta$ is negative.

To prove \eqref{eq:upper}, take $A=N+\log(2m)$ in
Lemma~\ref{lem:sector}. For $|\arg s|\le\theta_A$,
\begin{equation}\label{eq:upper3}
 |B_{P_N}(s)-B_{Q_N}(s)|\le C_m\poly(N)e^{-N}
 \begin{cases}
  |s|^{m/2},&0<|s|\le m^{-2},\\
  |s|,&m^{-2}<|s|\le256N,\\
  e^{-|s|/256},&|s|>256N.
 \end{cases}
\end{equation}
For small $|s|$ use \eqref{eq:cancel} and
$\|P_N-Q_N\|_{\rm var}=\tau_N\|\delta_0-V\|_{\rm var}$.
In the middle range, \eqref{eq:den} bounds the means by $C_m A$.
Integrating the modulus in \eqref{eq:var} costs a factor
$\sqrt{2\pi/\re s}$, leaving a factor $O(|s|)$ in \eqref{eq:int}.
For the last range use \eqref{eq:spacing} with $\rho=1$ and
$e^{-|s|/256}\le e^{-N}$. In logarithmic coordinates the right side
is integrable with weights $e^{\eta x}$, $|\eta|\le K_0+1$, since
$K_0+1<m/2$. The integrals are bounded by $C_m\poly(N)e^{-N}$.
This proves holomorphy around the required strip, and \eqref{eq:shift}
with $\theta_A\ge\pi/(N+C_m\log N)$ gives \eqref{eq:upper}.

\subsection{Reduction to the two sites nearest zero}\label{sec:pair}
To locate a nonzero contribution to \eqref{eq:mellin}, split the difference
into the response to the new atom and the change on the old sites,
\[
 G_N=B_{P_N}-B_{P_0},\qquad H_N=B_{P_0}-B_{Q_N},\qquad
 \Phi(s,z)=\int e^{uz-su^2/2}\dd P_0(u).
\]
For real $s>0$ the addition of mass $\tau_N$ at zero increases the
minimum in \eqref{eq:int} by
\[
 \frac{\tau_N e^{-sy^2/2}D_{P_0}(s,y)}
      {D_{P_0}(s,y)+\tau_N e^{-sy^2/2}}\,\mu_{P_0}(s,y)^2.
\]
Using $D_{P_0}(s,y)=e^{-sy^2/2}\Phi(s,sy)$ and $z=sy$ gives
\begin{equation}\label{eq:response}
 G_N(s)=\frac{\tau_N\sqrt s}{\sqrt{2\pi}}
 \int_\R e^{-z^2/(2s)}
 \left(\frac{\Phi_z(s,z)}{\Phi(s,z)}\right)^2
 \frac{\Phi(s,z)}{\Phi(s,z)+\tau_N}\dd z .
\end{equation}
Retaining the sites $\pm1$ in $\Phi$ gives $a_0e^{-s/2}\cosh z$.
Denote the resulting expression in \eqref{eq:response} by
\begin{equation}\label{eq:central}
 G_N^\circ(s)=\frac{\tau_N\sqrt s}{\sqrt{2\pi}}
 \int_\R \frac{e^{-z^2/(2s)}\tanh^2 z}{1+e^{s/2-N}/\cosh z}\dd z .
\end{equation}
These are the formulas in \cite[(4.5)--(4.6)]{lb} for the present sites.

We need the following version of \cite[(4.7)]{lb}. For some $c_m>0$
and all sufficiently large $N$, uniformly on the positive real axis
and on
\begin{equation}\label{eq:truncsector}
 0<S=\re s\le 3N/2,\qquad |\im s|\le c_m S,
\end{equation}
we have
\begin{equation}\label{eq:two}
 |G_N(s)-G_N^\circ(s)|\le C_m\tau_N |s| e^{-S}.
\end{equation}
To prove this, use the variable $y$ before the real substitution $z=sy$.
Choose $c_m$ so the fixed sector for the weights of $P_0$, $Q_N$ and
the restriction of $P_0$ to $\{\pm1\}$ contains \eqref{eq:truncsector}
in its interior. This is possible by the lower bounds on the old weights.
By \eqref{eq:den}, both $\Phi(s,sy)$ and its two-site version have
modulus at least $c'_m e^{-S/2+S|y|}$. Thus on \eqref{eq:truncsector},
\[
 \left|\frac{\tau_N}{\Phi(s,sy)}\right|
 \le C_m e^{-N+S/2}\le C_m e^{-N/4},
\]
and the same holds for the two-site version. In particular the posterior
means for $P_N,Q_N$ are uniformly bounded by $C_m$ throughout this region,
and their integrals are holomorphic locally there. On the positive ray
all the denominators are positive and the fractions
$\Phi/(\Phi+\tau_N)$ lie in $[0,1]$.

For $|y|\le3/2$, any site $|u|\ge2$ contributes at most
$C_m e^{S(|y|-3/2)}$ times the larger of the two central moduli, since
\[
 (|u|-1)|y|-(u^2-1)/2\le |y|-3/2.
\]
The same bound holds for the change in the factors after the Gaussian
in \eqref{eq:response}. Indeed, subtract the two quotients using the
denominator bounds, observing that the derivative $\Phi_z$ only introduces
a factor $u$ at each site. For $|y|>3/2$ boundedness of the factors
suffices. Returning to \eqref{eq:int} we obtain \eqref{eq:two} from
\[
 \int_\R e^{-Sy^2/2+S(|y|-3/2)}\dd y
 =2e^{-S}\int_0^\infty e^{-S(y-1)^2/2}\dd y
 \le C S^{-1/2} e^{-S}.
\]
The formula \eqref{eq:central} with real $z$ agrees with the two-site
integral in $y$ on \eqref{eq:truncsector} by analytic continuation.
In fact $|e^{s/2-N}/\cosh z|\le e^{-N/4}$ there for real $z$.
This avoids making a complex change of the $z$ contour in \eqref{eq:response}.
\subsection{Bounded frequencies}
Set $U_N(s)=(G_N(s)+H_N(s))/(\tau_N s)$ for $s>0$. We compare
the responses at $N$ and $hN$ as in \cite[(4.8)]{lb}.
For fixed $h>1$ and any compact rectangle in $|\im\zeta|\le K_0$,
\begin{equation}\label{eq:compact}
 N^{-1+i\zeta}\left(\frac{t_N^*(\zeta)}{\tau_N}
               -\frac{t_{hN}^*(\zeta)}{\tau_{hN}}\right)
   \ \longrightarrow\ -\int_2^{2h} v^{-i\zeta}\dd v
\end{equation}
uniformly on that rectangle. By \eqref{eq:mellin}, substituting $s=Nv$
gives the following expression for the left side,
\[
 \int_0^\infty v^{-i\zeta}\{U_N(Nv)-U_{hN}(Nv)\}\dd v.
\]
With $z=\sqrt s\,y$ the integral in \eqref{eq:central} divided by $\tau_Ns$
is a Gaussian expectation of
\[
 \frac{\tanh^2(\sqrt s\,y)}
 {1+\exp(s/2-N)/\cosh(\sqrt s\,y)} .
\]
At $s=Nv$, for $v>0$ and $v\ne2$, the fraction converges for almost
every $y$ to $\one_{\{v<2\}}$ and lies in $[0,1]$.
The term $H_N$ is bounded by $C_m\tau_N e^{-s/128}$ on the positive ray,
since $(1-m\tau_N)P_0\le Q_N\le(1+m\tau_N)P_0$ and we may apply
\eqref{eq:int} and \eqref{eq:spacing} to $P_0$. Equation~\eqref{eq:two} proves
that $U_N(Nv)-U_{hN}(Nv)\to-\one_{\{2<v<2h\}}$ for $v>0$ outside
the two endpoints.

For uniform integrability, \eqref{eq:var} bounds $U_N$ on the positive ray
by a constant depending only on the sites. For $s\le N$ the mean for
$P_N$ differs from the mean for $P_0$ by $O_m(e^{-N/2})$ since
$\Phi(s,sy)\ge a_0 e^{-s/2}$. The same holds for $Q_N$ by the ordinary
weight ratios. In \eqref{eq:var} the normalized signed perturbation is
always $\delta_0-V$, so $|U_N-U_{hN}|\le C_m e^{-N/2}$ on this range.
For $0<s\le1$ an additional bound $C_m s^{m/2-1}$ follows by Taylor
expansion as in \eqref{eq:cancel}, using real weighted means on fixed sites.
Taking the geometric mean of the two bounds with weights $1/3,2/3$
gives $|U_N-U_{hN}|\le C_m e^{-N/6}s^{(m-2)/3}$ there.
In particular, the absolute integral over $0<v\le1$ is at most
\[
 C_m N^{K_0-1}\left(
 e^{-N/6}\int_0^1 s^{(m-2)/3-K_0}\dd s+
 e^{-N/2}\int_1^N s^{-K_0}\dd s\right)=o(1),
\]
since $(m-2)/3>K_0$. For $v\ge256h$, \eqref{eq:spacing} with
$A=hN+O_m(1)$ bounds the weighted integrand by
$C_m\poly(N)v^{K_0}e^{hN-Nv/128}$, dominated by $C_{m,h}v^{K_0}e^{-v/512}$
for large $N$. On $[1,256h]$ the integrands are bounded in modulus by
$C_m v^{K_0}$. Applying dominated convergence to the absolute difference
from the limit with this weight proves \eqref{eq:compact} uniformly.
For $h$ sufficiently close to one the limiting integral divided by
$(2h-2)2^{-i\zeta}$ is uniformly close to $-1$. The factor $N^{-1+i\zeta}$ never
vanishes, so \eqref{eq:compact} supplies a nonvanishing combination of
$t_N$ and $t_{hN}$ with coefficients $(1+\tau_N)/\tau_N$ and
$-(1+\tau_{hN})/\tau_{hN}$.

\subsection{A lower bound near the frequency \texorpdfstring{$N^2/\pi$}{N squared over pi}}\label{sec:high}
It remains to prove \eqref{eq:lower}. We follow the two contour deformations
of \cite[(5.1)--(5.3)]{lb}. All error bounds in this subsection hold
uniformly for
\begin{equation}\label{eq:box}
 \zeta=\omega+i\eta=N^2/\pi+w,\qquad
 |\re w|,|\im w|\le K_0,\qquad \lambda=-1/2-i\zeta.
\end{equation}
The constants may depend on the fixed $K_0=m/4$.

\step{Reduction of the Mellin integral}
Put $b=3N/2$, $\beta=5\pi/b$, and let $\Gamma$ run from $b-5\pi i$
to $b$ and then along the real axis to infinity. We claim
\begin{align}
 t_N^*(\zeta)&=\frac{\tau_N}{\sqrt{2\pi}}I_N(\zeta)+O_m(e^{-9N/4}),
                                                         \label{eq:rare}\\
 I_N(\zeta)&=\int_{\Gamma}\int_\R
 \frac{s^\lambda e^{-z^2/(2s)}\tanh^2 z}
 {1+e^{s/2-N}/\cosh z}\dd z\dd s .\notag
\end{align}
In \eqref{eq:mellin} replace $(0,b)$ by $s=(1-i\beta)r$, $0<r<b$,
followed by the segment to $b$. The angle of this deformation need
not be covered by \eqref{eq:upper3}. Instead, for large $N$ we have
$\beta<c_m$ in \eqref{eq:truncsector}. Section~\ref{sec:pair} gives
bounded means there. For $|s|\le m^{-2}$, use \eqref{eq:taylor}
with center zero, $D=m$ and the pair $P_N,Q_N$. This bounds the
difference of the $B$ functions by $C_m\tau_N |s|^{m/2}$.
The arc of radius $\epsilon$ at the origin therefore contributes
$O_m(\tau_N\epsilon^{m/2+\eta})$, which tends to zero since $|\eta|\le K_0$.
For $|s|>m^{-2}$ on the sloping segment, \eqref{eq:var} and bounded means
give $C_m\tau_N |s|$. On the entire segment,
\[
 |s^{-i\omega}|=\exp(-\omega\arctan\beta)
                  =\exp\{-(10/3+o(1))N\}.
\]
The integral of the remaining factors costs at most a fixed power of $N$.

On $\Gamma$ split $B_{P_N}-B_{Q_N}=G_N+H_N$. The two measures defining
$H_N$ have all site weights bounded below in terms of $m$, so their
sector in \eqref{eq:spacing} is fixed. Rotate the $H_N$ integral from
$\Gamma$ onto the continuation of the sloping ray for $r\ge b$.
The closing arc vanishes by \eqref{eq:spacing}, and the same angular
factor bounds this integral. For $G_N$, the replacement by $G_N^\circ$
on $\Gamma$ costs at most $C_m\tau_N\poly(N)e^{-3N/2}$ by
\eqref{eq:two}, using $\arg s\le0$ on $\Gamma$.
Substitution of \eqref{eq:central} proves \eqref{eq:rare}.

\step{The first pole}
For $z\in\R$, set $p(z)=2(N+\log\cosh z-\pi i)$ and $p_0=2(N-\pi i)$.
We claim that the residue gives
\begin{equation}\label{eq:pole}
 I_N(\zeta)=4\pi i\int_\R p(z)^\lambda e^{-z^2/(2p(z))}
                 \tanh^2 z\dd z+O_m(e^{-1.06N}).
\end{equation}
On the vertical part of $\Gamma$ the denominator is bounded away from
zero. On the unbounded real part, split at $|z|=s/4$. Inside this range
the reciprocal denominator is at most $e^{N-s/4}$, and outside it the
Gaussian has an exponentially small integral for large $s$. This proves
absolute convergence, so we can integrate first in $s$.
For fixed real $z$ displace $\Gamma$ to $s=x-5\pi i$, $x\ge b$.
The closing segment at infinity vanishes by the denominator's exponential
growth. The zeros of the denominator have real part
$2(N+\log\cosh z)\ge 2N$ and imaginary parts $2(2j+1)\pi$, $j\in\mathbb Z$.
Only $p(z)$ is crossed. Its denominator derivative is $-1/2$.
Clockwise orientation gives the coefficient $(-2\pi i)(-2)=4\pi i$.

On the displaced line the denominator has modulus at least
$\max(1,e^{x/2-N}/\cosh z)$, since $e^{-5\pi i/2}=-i$.
For large $N$ and $x\ge b$, we have
$\omega\arctan(5\pi/x)\ge4.9N^2/x$ and
$\re(1/(2s))\ge0.49/x$. Bounding $|s|^{\eta-1/2}$ by $C_me^{x/1000}$
and using $\log\cosh z\le |z|$, we obtain the following upper bound
on the logarithm of the modulus of the integrand in \eqref{eq:rare}.
\begin{align*}
 &C_m+x/1000-4.9N^2/x-0.49z^2/x-0.3(x/2-N-|z|)\\
 &\qquad\le C_m-(x+|z|)/1000+0.3N-4.9N^2/x-\kappa x\\
 &\qquad\le C_m-(x+|z|)/1000-1.06N .
\end{align*}
The first inequality uses the maximum of $0.301|z|-0.49z^2/x$, giving
$\kappa=0.15-0.002-0.301^2/(4\cdot0.49)$. The second uses
$2\sqrt{4.9\kappa}>1.36$. Integration proves \eqref{eq:pole}.

\step{A nonzero leading term}
We next show that
\begin{equation}\label{eq:saddle}
 \frac{N^{3/2}I_N(\zeta)}{p_0^\lambda}
 \longrightarrow 8\pi i(1-i)^3\int_0^\infty v^2e^{-v^2/\pi}\dd v\ne0.
\end{equation}
Since $\arg p_0=-\arctan(\pi/N)$, \eqref{eq:box} gives
\begin{equation}\label{eq:pzero}
 |p_0^\lambda|=|p_0|^{\eta-1/2}e^{-\omega\arctan(\pi/N)}
              \ge c_m N^{-K_0-1} e^{-N}.
\end{equation}
Thus the remainder in \eqref{eq:pole} is negligible after normalization.

The integrand of the residue is even. On the positive half-line continue
$\log\cosh z$ by
\[
 \mathcal L_0(z)=z+\log\big((1+e^{-2z})/2\big),\qquad \re z>0,
\]
with its regular extension at zero. Use $p(z)=2(N+\mathcal L_0(z)-\pi i)$.
Deform the positive half-line to the segment $z=(1-i)r$, $0\le r\le2\pi$,
followed by the ray $z=r-2\pi i$, $r\ge2\pi$.
In the intervening region $\cosh z$ has no zeros and
$\re\mathcal L_0(z)$ is bounded below, so $\re p(z)>0$ for large $N$.
On a closing segment with $\re z\to\infty$, $p(z)=2z+O_N(1)$,
giving exponential decay from $e^{-z^2/(2p(z))}$ for fixed $N$.

On the ray, let $a_r=N+\log\cosh r$, so $p(z)=2(a_r-3\pi i)$ and
$N+r-\log 2\le a_r\le N+r$. Directly,
\[
 \re\frac{z^2}{2p(z)}
 =\frac{(r^2-4\pi^2)a_r+12\pi^2r}{4(a_r^2+9\pi^2)}
 \ge\frac{0.24r^2}{N+r}-1,\qquad
 \omega\arg p(z)\le-\frac{2.9N^2}{N+r}
\]
for large $N$, using $\arctan(t)/t\to1$ as $t\to0$ in the second bound.
For $u\ge0$,
$(2.9+0.24u^2)/(1+u)\ge1.2+0.02u$ by completing the square.
Taking $u=r/N$ shows that the ray contributes at most
$C_m\int_{2\pi}^\infty (N+r)^{K_0}e^{-1.2N-0.02r}\dd r=O_m(e^{-1.1N})$.

On the segment $\im\mathcal L_0((1-i)r)<0$ for $r>0$. For $0<r<\pi/2$
use $\im\cosh((1-i)r)=-\sinh r\sin r<0$ and continuity of the logarithm.
For $r\ge\pi/2$ the argument of $1+e^{-2z}$ belongs to $(-\pi/2,\pi/2)$.
Also $\mathcal L_0((1-i)r)=-ir^2+O(r^4)$ at zero. Uniformly for
$0\le r\le2\pi$, with removable values at zero,
\[
 \frac{\lambda}{Nr^2}\log\frac{p((1-i)r)}{p_0}
 =\frac{\lambda}{Nr^2}\log\left(1+\frac{\mathcal L_0((1-i)r)}{N-\pi i}\right)
 \longrightarrow -\frac{i}{\pi}\frac{\mathcal L_0((1-i)r)}{r^2}.
\]
The limit has strictly negative real part on this compact interval,
including $-1/\pi$ at zero. After division by $p_0^\lambda$ the absolute
integrand in \eqref{eq:pole} is therefore at most $C_m r^2e^{-cNr^2}$.
With $r=v/\sqrt N$,
\[
 (p(z)/p_0)^\lambda\longrightarrow e^{-v^2/\pi},\qquad
 N\tanh^2 z\longrightarrow(1-i)^2v^2,\qquad e^{-z^2/(2p(z))}\longrightarrow1.
\]
The Jacobian is $(1-i)/\sqrt N$. Dominated convergence with majorant
$C_m v^2e^{-cv^2}$, and the factor two from evenness, give
\eqref{eq:saddle} uniformly in \eqref{eq:box}.

Combining \eqref{eq:rare}, \eqref{eq:saddle} and \eqref{eq:pzero} yields
\[
 |t_N(\zeta)|\ge
 \frac{c_m N^{-K_0-5/2}e^{-2N}-C_me^{-9N/4}}{1+\tau_N}
 \ge N^{-J}e^{-2N}
\]
for sufficiently large fixed $J$ and all large $N$ depending on $m$.
This proves \eqref{eq:lower} and completes the proofs of
Lemmas~\ref{lem:atom} and~\ref{lem:approx}, hence Theorem~\ref{th:main}.

\section*{Use of artificial intelligence}
OpenAI's ChatGPT developed the argument and drafted the manuscript in response
to questions from the author. ChatGPT was also used to review the proof
and write checks of finite algebraic identities and numerical inequalities.
Parts of the manuscript have been checked and understood by a human.
The proof has not been formally verified.


\begin{thebibliography}{9}
\small\raggedright
\bibitem{guo}
D. Guo, Y. Wu, S. Shamai (Shitz) and S. Verd\'u (2011).
Estimation in Gaussian noise: Properties of the minimum mean-square error.
\emph{IEEE Transactions on Information Theory} \textbf{57}, 2371--2385.
\arxiv{1004.3332}.

\bibitem{lb}
J. A. Lara Benitez (2026).
A counterexample to the MMSE conjecture.
\arxiv{2612.27963v1}, 17 December 2026.

\bibitem{mps}
P. Mansanarez, G. Poly and Y. Swan (2024).
Derivatives of entropy and the MMSE conjecture.
\emph{IEEE Transactions on Information Theory} \textbf{70}, 7647--7663.
\arxiv{2311.04831}.

\bibitem{immse}
D. Guo, S. Shamai (Shitz) and S. Verd\'u (2005).
Mutual information and minimum mean-square error in Gaussian channels.
\emph{IEEE Transactions on Information Theory} \textbf{51}, 1261--1282.
\arxiv{cs/0412108}.
\end{thebibliography}
\end{document}